\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\input{glyphtounicode}
\usepackage[utf8]{inputenc}
\usepackage{amssymb}
\usepackage[hmargin=1.1in,vmargin=1in]{geometry}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\R}{\mathbb R}
\newcommand{\N}{\mathbb N}
\newcommand{\eps}{\varepsilon}
\newcommand{\E}{\mathbb E}
\renewcommand{\P}{\mathbb P}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\sign}{\operatorname{sign}}
\newcommand{\avg}[1]{\bar x_{#1}}
\newcommand{\Nthr}{N_{\mathrm{thr}}}

\title[Predicting the size of a study]{Predicting the size of a study\\ from a small pilot study}
\author{Chris Ozols}
\date{December 30, 2026}

\begin{document}

\begin{abstract}
A study measures $d$ effects at once. Each round gives one reading of every effect, the true value plus standard normal noise, and all readings are independent. The needed size of the study is the least number of rounds from which on the averages have the right sign for all $d$ effects with probability at least $90\%$. The allowed truths have effect sizes between $r$ and $Br$, where $0<r\le1$ is known, and the largest size is at most $H$ times the smallest. A pilot of $m$ rounds with a possibly randomized rule forecasts the needed size within a factor $C$ if for every allowed truth, with probability at least $90\%$, its number is at least the needed size and at most $C$ times it. For fixed $B$, $H$ and $C$ with $C>1$ and $1\le H\le B$, as $d\to\infty$ and uniformly in $r$, a pilot that costs a vanishing share of the study can do this if and only if $H^2\le C$. The study needs order $\log d/r^2$ rounds. The smallest pilot has order $\max(1,1/(r^2\sqrt d))$ if $H^2<C$ (the lower bound assumes $C<B^2$), order $\max(1,\log d/(r^2\sqrt d\log\log d))$ if $H^2=C$ (the lower bound assumes $H<B$), and the order of the study if $H^2>C$. A forecast can also cost far more than the study. We show this for one estimator, hard thresholding at $\sqrt{2\log d/n}$ after $n$ rounds, and two scenarios: the first five effects equal $\log d$, and the others are all zero or all of size $\sqrt{2/(d-5)}$ with unknown signs. For large $d$, $16$ rounds are enough in the first scenario to estimate the vector of effects within distance $1$ with probability at least $90\%$. But a pilot that forecasts within a fixed factor in both scenarios needs order $\sqrt d$ rounds, and this order is enough. All theorems have been proved formally in Lean~4. The question and the proofs were found by AI systems, as described in Section~\ref{sec:provenance}.
\end{abstract}

\maketitle

\section{Introduction}

How many observations a study needs depends on facts that the study is supposed to find out. So one often plans it with a pilot, that is, with a few observations. Brennan, Vinayak and Jamieson~\cite{BVJ20} point out that this does not help for a single hypothesis, where estimating the effect size is as expensive as the experiment itself, and show that it can help a lot for many hypotheses. We ask when a pilot that is much smaller than the study can predict the size of the study within a constant factor, and when this is as hard as the study itself. For a study that has to find the signs of many effects, the answer depends on how much the effects differ in size.

\subsection*{The model}
There are $d$ effects with unknown true values $\mu=(\mu_1,\dots,\mu_d)\in\R^d$. One \emph{round} gives one reading of each effect, namely $\mu_i$ plus standard normal noise. All readings are independent. After $n\ge1$ rounds let $\avg i$ be the average of the $n$ readings of effect $i$. The study reports the signs of the averages. Let
\begin{equation}\label{eq:N}
N(\mu)=\min\bigl\{n\ge1:\ \P_\mu\bigl(\sign\avg i=\sign\mu_i\text{ for all }i\bigr)\ge\tfrac9{10}\text{ after $k$ rounds, for every }k\ge n\bigr\}
\end{equation}
be the \emph{needed size} of the study. It exists if all $\mu_i\ne0$, see~\eqref{eq:F}. For $0<r\le1$, $B>0$ and $H>0$ the \emph{allowed truths} are the vectors in
\[
\Theta_d(r,B,H)=\bigl\{\mu\in\R^d:\ r\le|\mu_i|\le Br\text{ and }|\mu_i|\le H|\mu_j|\text{ for all }i,j\bigr\}.
\]
So $B$ limits what is unknown about the scale of the effects, and $H$ is the spread within one truth. The numbers $d,r,B,H$ are known and the signs are not. A \emph{pilot} of $m\ge0$ rounds with a \emph{rule} turns the $m$ rounds of readings, possibly with the help of extra randomness, into a number $b\in\N$. Let $C\ge1$. We say that $m$ rounds \emph{can forecast within the factor $C$} on a set $S$ of truths if there is a rule such that
\begin{equation}\label{eq:forecast}
\P_\mu\bigl(N(\mu)\le b\le C\,N(\mu)\bigr)\ge\tfrac9{10}\qquad\text{for every }\mu\in S .
\end{equation}
The rule may depend on $d,r,B,H,C$ and $m$. The guarantee is for every single truth in $S$ and not only on average.

\subsection*{The dividing line}
Throughout, $C$, $B$ and $H$ are fixed and $d$ grows.

\begin{theorem}\label{thm:line}
Let $C>1$ and $1\le H\le B$. The following are equivalent:
\begin{enumerate}
\item[(i)] for every $\eta>0$ there is $d_0$ such that for all $d\ge d_0$ and all $r\in(0,1]$ there is an $m$ with $m\le\eta N(\mu)$ for all $\mu\in\Theta_d(r,B,H)$ such that $m$ rounds can forecast within the factor $C$ on $\Theta_d(r,B,H)$;
\item[(ii)] $H^2\le C$.
\end{enumerate}
\end{theorem}

\begin{theorem}\label{thm:orders}
There are positive constants $c$, $c'$, $K$ and $d_0$ that depend only on $C$, $B$ and $H$ such that the following holds for all $d\ge d_0$ and all $r\in(0,1]$. Here $\Theta=\Theta_d(r,B,H)$, and ``forecast'' means to forecast within the factor $C$ on $\Theta$. In {\rm(b)--(g)} we assume $C>1$ and $H\ge1$, and except in~{\rm(c)} also $H\le B$.
\begin{enumerate}
\item[(a)] If $B\ge1$, then $c\,\log d/r^2\le N(\mu)\le c'\log d/r^2$ for all $\mu\in\Theta$.
\item[(b)] If $H^2<C$ and $m\ge K\max\bigl(1,\frac1{r^2\sqrt d}\bigr)$, then $m$ rounds can forecast.
\item[(c)] If $C<B^2$ and $m$ rounds can forecast, then $m\ge1$ and $m\ge\frac{c}{r^2\sqrt d}$.
\item[(d)] If $H^2>C$ and $m$ rounds can forecast, then $m\ge c\,\frac{\log d}{r^2}$.
\item[(e)] If $m\ge K\frac{\log d}{r^2}$, then $m$ rounds can forecast.
\item[(f)] If $H^2=C$ and $m\ge K\max\bigl(1,\frac{\log d}{r^2\sqrt d\,\log\log d}\bigr)$, then $m$ rounds can forecast.
\item[(g)] If $H^2=C$ and $H<B$, and $m$ rounds can forecast, then $m\ge c\,\frac{\log d}{r^2\sqrt d\,\log\log d}$.
\end{enumerate}
\end{theorem}

In~(g) we have $C=H^2<B^2$, so $m\ge1$ by~(c). The condition $C<B^2$ in~(c) has a simple reason. If $C>B^2$, then for large $d$ a fixed number is a valid forecast without any pilot (see Section~\ref{sec:lower}). For $C=B^2$ we prove no lower bound.

\subsection*{Why the line is at the square root}
The needed size is governed by the weakest effects. A small pilot sees only pooled quantities well, such as the mean squared size $M=\frac1d\sum_i\mu_i^2$, because it can average over all $d$ effects. This gives the lower bound $N(\mu)\ge q_d/M$ with a known number $q_d\sim2\log d$. But about the smallest size it only gives $\sqrt M/H\le\min_i|\mu_i|\le\sqrt M$, so it leaves $N(\mu)$ uncertain by a factor up to $H^2$. If $H^2<C$, this does not matter. If $H^2>C$, one has to see whether there are a few weak effects. These can be so few that $M$ hardly shows them but so many that they determine $N(\mu)$. In the proof of~(d) they are hidden from all moments of the sizes up to an order proportional to $\log d$, and a pilot that is a small enough fraction of the study sees almost nothing but these moments. If $H^2=C$, there is a small margin, because weak effects that determine $N(\mu)$ cannot be arbitrarily few: $N(\mu)$ stays below the extreme value $Cq_d/M$ by a relative amount at least of order $\log\log d/\log d$. Measuring $M$ with this precision costs the additional factor $\log d/\log\log d$.

\subsection*{A forecast that costs more than the study}
Now the task is to estimate the whole vector $\mu$ within Euclidean distance $1$ by hard thresholding. After $n$ rounds let $\hat\mu_i=\avg i$ if $|\avg i|>\sqrt{2\log d/n}$, and $\hat\mu_i=0$ otherwise. Let $\Nthr(\mu)$ be the least $n\ge1$ such that $\P_\mu(\sum_i(\hat\mu_i-\mu_i)^2\le1)\ge\frac9{10}$ after $k$ rounds, for every $k\ge n$. It exists for every $\mu\in\R^d$ (Section~\ref{sec:dearer}). For $d>5$ we consider two scenarios. In both, the first five entries of the truth are equal to $+\log d$. In the first scenario all other entries are $0$, and we call this vector $\theta^0$. In the second they are $s_i\sqrt{2/(d-5)}$ with arbitrary signs $s_i\in\{1,-1\}$, and we call these vectors $\theta^s$. Let $S_d$ consist of $\theta^0$ and all $\theta^s$. A forecast is defined by~\eqref{eq:forecast} with $\Nthr$ in place of $N$.

\begin{theorem}\label{thm:dearer}
For every $C\ge1$ there are positive constants $c$, $K$ and $d_0$ such that for all $d\ge d_0$:
\begin{enumerate}
\item[(i)] $\Nthr(\theta^0)\le16$;
\item[(ii)] if $m$ rounds can forecast $\Nthr$ within the factor $C$ on $S_d$, then $m\ge c\sqrt d$;
\item[(iii)] every $m\ge K\sqrt d$ can forecast $\Nthr$ within the factor $C$ on $S_d$.
\end{enumerate}
\end{theorem}

In the second scenario more than $16C$ rounds are needed for large $d$ (Lemma~\ref{lem:two}). So with $16$ rounds the study would be finished in the first scenario, but it takes about $\sqrt d$ rounds to find out that $16$ rounds are enough. The rule may know everything but the scenario and the signs. This makes~(ii) stronger, but~(iii) is a statement about these scenarios only. For all $\mu\in\R^d$, (ii) would hold for an empty reason: if $t$ is the only nonzero entry of $\mu$, then for large $d$ the needed size jumps from $1$ to about $2\log d$ as $t$ passes $1$, and no pilot of any size can tell on which side of $1$ such a $t$ lies.

The lower bound~(ii) follows from the ideas behind known lower bounds for confidence balls. Baraud~\cite[Theorem~3.1]{Bar04} shows the following for a confidence ball in $\R^d$ that is valid for all mean vectors, if the error levels are small enough: whatever the true mean vector is, the upper quantiles of the squared radius at these levels are at least of order $\sqrt d$ times the noise variance. He derives this from a lower bound for a testing problem.

\subsection*{Limits of the result}
The number $\sqrt C$ belongs to the tolerance $C$ that one chooses and is not a universal constant. The dividing line is a statement about many effects, and our constants are not explicit. For finitely many effects a small pilot can still work somewhat beyond the line. For $d=10^6$, $C=2$, $B=4$ and $r=\frac14$ the needed sizes lie between $27$ and $431$. According to floating-point calculations, which are not part of the proofs, one round is then still enough for $H=1.5>\sqrt2$, while for $H=4$ even $43$ rounds are not. The noise is normal with a known variance that is the same for all effects, and all readings are independent. The method of the study is fixed in advance. The pilot has a fixed size and makes one forecast, so pilots that decide themselves when to stop are not covered, and neither is the error rate of a study that uses the pilot data again. Theorem~\ref{thm:dearer} is about one estimator and two scenarios.

\subsection*{Related work}
The closest earlier work that we know is~\cite{BVJ20}. For a multiple testing experiment whose effect sizes are drawn from an unknown distribution, the authors estimate from a pilot the fraction of this distribution above each given size, with a guarantee against overestimation. They use this to choose the design of the main experiment and to bound its cost, and they show that the presence of effects can be detected with far fewer observations than it takes to identify them. So both the question and the contrast between one and many effects are in their paper. The dividing line adds an exact condition for one fixed task. It says for which spreads a cheap pilot gives a forecast that is correct up to the factor $C$ in both directions, for every allowed truth. In particular, many effects alone do not make the pilot cheap.

Planning with a first sample is a classical subject. In Stein's two-stage procedure~\cite{Ste45}, which we know from the account in~\cite[Section~2]{Nak94}, the first sample estimates an unknown variance and so determines the total sample size for a confidence interval of given length. Taylor and Muller~\cite{TM95} give exact confidence intervals for power and sample size in a linear model with an estimated variance. Zehetmayer, Graf and Posch~\cite{ZGP15} estimate the distribution of many effects at an interim analysis and choose the size of the second stage accordingly. We have seen only the abstract of~\cite{TM95}. Mahmood et al.~\cite{Mah22} study empirically how much more training data a learning system needs.

Kong and Valiant~\cite{KV18}, who extend earlier results cited there, study linear regression with $d$ variables. In the basic case of independent standard normal variables and independent noise, order $\sqrt d$ samples are enough to estimate to a fixed accuracy how well the best linear function predicts the label, while order $d$ samples are needed to approximate this function. In the opposite direction, Balcan, Hanneke and Wortman Vaughan~\cite{BHW10} distinguish the number of labels after which an active learner has a good classifier from the number after which it can also verify this, which can be much larger. Theorem~\ref{thm:dearer} is an example of the same phenomenon.

Our lower bounds compare mixtures of normal distributions whose moments agree or almost agree. This method is well known, see Cai and Low~\cite{CL11}. Carpentier, Delattre, Roquain and Verzelen~\cite{CDRV21} use it for the estimation of the smallest of many normal means when at least a given number of the means are equal to the smallest one. This is related to our case $H^2>C$, where the weakest effects are hard to see.

\section{The needed size}

Let $\varphi$ and $\Phi$ be the density and the distribution function of the standard normal distribution, and $T(z)=1-\Phi(z)$.

\begin{lemma}\label{lem:normal}
{\rm(a)} For $z\ge0$ we have $\varphi(z+1)\le T(z)\le e^{-z^2/2}$. {\rm(b)} For $z\ge1$ we have $\frac1{10z}\varphi(z)\le T(z)\le\frac1z\varphi(z)$. {\rm(c)} The function $x\mapsto\log\Phi(\sqrt x)$ is increasing and concave on $[0,\infty)$.
\end{lemma}

\begin{proof}
The lower bounds follow by integrating the decreasing function $\varphi$ over $[z,z+1]$ and $[z,z+\frac1z]$, since $\varphi(z+\frac1z)=\varphi(z)e^{-1-1/(2z^2)}\ge\frac1{10}\varphi(z)$ for $z\ge1$. The upper bound in~(a) is well known, and the one in~(b) is $\int_z^\infty\varphi(t)\,dt\le\int_z^\infty\frac tz\varphi(t)\,dt$. The derivative of the function in~(c) is $\varphi(\sqrt x)/(2\sqrt x\,\Phi(\sqrt x))$ for $x>0$, a product of positive decreasing functions.
\end{proof}

Let $\mu\in\R^d$ with $a_i:=|\mu_i|>0$ for all $i$, and let $M=\frac1d\sum_ia_i^2$. After $n$ rounds the averages $\avg i$ are independent and normal with mean $\mu_i$ and variance $\frac1n$. So the probability in~\eqref{eq:N} for $n$ rounds is $F_\mu(n)$, where
\begin{equation}\label{eq:F}
F_\mu(x)=\textstyle\prod_{i=1}^d\Phi(\sqrt x\,a_i)\qquad(x\ge0).
\end{equation}
This function is continuous and strictly increasing with limit $1$. Hence $N(\mu)$ exists and is the least integer $n\ge1$ with $F_\mu(n)\ge\frac9{10}$. For real $x>0$ it follows that
\begin{equation}\label{eq:cross}
F_\mu(x)\ge\tfrac9{10}\ \Rightarrow\ N(\mu)\le\lceil x\rceil,\qquad F_\mu(x)<\tfrac9{10}\ \Rightarrow\ N(\mu)>x .
\end{equation}
Let $q=q_d>0$ be the number with $\Phi(\sqrt q)^d=\frac9{10}$.

\begin{lemma}\label{lem:size}
{\rm(a)} We have $q/M\le N(\mu)\le\lceil q/\min_ia_i^2\rceil$. If all $a_i$ are equal to $a$, then $N(\mu)=\lceil q/a^2\rceil$. {\rm(b)} As $d\to\infty$, $q_d/(2\log d)\to1$. {\rm(c)} With $\lambda=\log\frac{10}9<1$ we have $\frac\lambda2\le d\,T(\sqrt q)\le\lambda$.
\end{lemma}

\begin{proof}
(a) If $x=q/\min a_i^2$, then $F_\mu(x)\ge\Phi(\sqrt q)^d=\frac9{10}$. This gives the upper bound. By Lemma~\ref{lem:normal}(c) and Jensen's inequality, $F_\mu(n)\le\Phi(\sqrt{nM})^d$. So $F_\mu(n)\ge\frac9{10}$ implies $nM\ge q$. If all $a_i=a$, then $M=a^2$ and both bounds agree, since $N(\mu)$ is an integer.

(b) Let $0<\eta<1$. For $z^2=2(1+\eta)\log d$ we have $\Phi(z)^d\ge1-d\,T(z)\ge1-d^{-\eta}$ by Lemma~\ref{lem:normal}(a), and this is at least $\frac9{10}$ for large $d$. So $q\le z^2$. For $z+1=\sqrt{2(1-\eta)\log d}$ we have $\Phi(z)^d\le e^{-d\,T(z)}\le\exp(-d^\eta/\sqrt{2\pi})<\frac9{10}$ for large $d$. So $q\ge z^2$, and $z^2/(2\log d)\to1-\eta$.

(c) We have $-\log(1-T(\sqrt q))=\lambda/d$ and $T(\sqrt q)\le\frac12$, and $t\le-\log(1-t)\le2t$ for $0\le t\le\frac12$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:orders}{\rm(a)}]
This logarithmic cost of many simultaneous decisions is standard. For $\mu\in\Theta$ we have $r\le a_i\le Br$, so Lemma~\ref{lem:size}(a) gives $q/(B^2r^2)\le N(\mu)\le q/r^2+1$. The claim follows from Lemma~\ref{lem:size}(b), since $\log d/r^2\ge1$ for $d\ge3$.
\end{proof}

\section{Pilots that are large enough}\label{sec:upper}

In this section and the next one ``for large $d$'' means for $d\ge d_0$, where $d_0$ depends only on $C$, $B$ and $H$, and in particular not on $r$. For a pilot of $m\ge1$ rounds let $U=\frac1d\sum_{i=1}^d\avg i^{\,2}-\frac1m$. Since $\avg i=\mu_i+G_i/\sqrt m$ with independent standard normal $G_i$, we have $\E U=M$ and $\Var U=\frac1d\bigl(\frac{4M}m+\frac2{m^2}\bigr)$. By Chebyshev's inequality, for $\eps>0$,
\begin{equation}\label{eq:cheb}
\P\bigl(|U-M|>\eps M\bigr)\le\frac1{d\eps^2}\Bigl(\frac2{(mM)^2}+\frac4{mM}\Bigr).
\end{equation}
For $\mu\in\Theta$ we have $r^2\le M\le B^2r^2\le B^2$.

\begin{proof}[Proof of Theorem~\ref{thm:orders}{\rm(b)}]
Let $H^2<C$ and choose $\eps\in(0,1)$ with $C_1:=H^2\frac{1+\eps}{1-\eps}<C$. If $m\ge K\max(1,1/(r^2\sqrt d))$ with $K\ge1$, then $mM\ge mr^2\ge K/\sqrt d$, and the right side of~\eqref{eq:cheb} is at most $(\frac2{K^2}+\frac4K)/\eps^2$. This is at most $\frac1{10}$ if $K$ is large. The forecast is $b=\lceil H^2q(1+\eps)/U\rceil$, or $b=0$ if $U\le0$. Suppose that $|U-M|\le\eps M$. Since $\min a_i^2\ge\max a_i^2/H^2\ge M/H^2$, Lemma~\ref{lem:size}(a) gives $b\ge\lceil H^2q/M\rceil\ge N(\mu)$. On the other hand, $b\le C_1q/M+1\le Cq/M\le C\,N(\mu)$ for large $d$, since $(C-C_1)q/M\ge(C-C_1)q/B^2\to\infty$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:orders}{\rm(e)}]
This is elementary, because so many rounds show every single size up to a small relative error. Choose $\eps\in(0,\frac14)$ with $(1-2\eps)^{-2}<C$, and let $m\ge4\eps^{-2}\log d/r^2$. The probability that $|\avg i-\mu_i|>\eps r$ for some $i$ is at most $2d\,T(\eps r\sqrt m)\le2d\,e^{-2\log d}=\frac2d\le\frac1{10}$ for large $d$. Otherwise the numbers $\tilde a_i=\max(|\avg i|-\eps r,(1-2\eps)r)$ satisfy $(1-2\eps)a_i\le\tilde a_i\le a_i$, because $r\le a_i$. The forecast is $b=N(\tilde a)$. Since $F_{\tilde a}\le F_\mu$, we have $b\ge N(\mu)$. For $n\ge N(\mu)/(1-2\eps)^2$ we have $F_{\tilde a}(n)\ge F_\mu((1-2\eps)^2n)\ge\frac9{10}$. So $b\le N(\mu)/(1-2\eps)^2+1\le C\,N(\mu)$ for large $d$, since $N(\mu)\ge q/B^2\to\infty$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:orders}{\rm(f)}]
Let $H^2=C$ and $\ell=\log q$. The estimate $N(\mu)\le\lceil Cq/M\rceil$ from the proof of~(b) leaves no room for an error in $U$. The following improvement does.

\emph{Claim. For large $d$ and all $\mu\in\Theta$ we have $F_\mu(x)\ge\frac9{10}$ for $x=C(q-\frac\ell2)/M$.}

To prove it, let $y_i=a_i^2/M$. These numbers have the mean $1$, and $\max y_i\le C\min y_i$. So $\min y_i\ge\frac1C\max y_i\ge\frac1C$. We write $\min y_i=(1+\delta)/C$ with $\delta\ge0$. Then $\max y_i\le1+\delta$. Since $\prod(1-t_i)\ge1-\sum t_i$ for $t_i\in[0,1]$, it is enough to show that $\sum_iT\bigl(\sqrt{Cy_i(q-\ell/2)}\bigr)\le\frac1{10}$. Let $z=\frac12(1+\frac1C)<1$.

The terms with $y_i>z$ have $Cy_i>\frac{C+1}2$. By Lemma~\ref{lem:normal}(a) their sum is at most $d\exp\bigl(-\frac{C+1}4(q-\frac\ell2)\bigr)$. This tends to $0$ by Lemma~\ref{lem:size}(b), since $\frac{C+1}4\cdot2>1$.

Next we count the $i$ with $y_i\le z$. The numbers $1+\delta-y_i$ are nonnegative with sum $d\delta$, and for these $i$ they are at least $1-z$. So there are at most $d\delta/(1-z)$ such $i$. For each of them $Cy_i\ge1+\delta$. By Lemma~\ref{lem:normal}(b), for large $d$,
\[
\frac{T\bigl(\sqrt{(1+\delta)(q-\ell/2)}\bigr)}{T(\sqrt q)}\le\frac{10\sqrt q}{\sqrt{(1+\delta)(q-\ell/2)}}\,\exp\Bigl(\frac q2-\frac{(1+\delta)(q-\ell/2)}2\Bigr)\le20\,q^{1/4}e^{-\delta q/4},
\]
where we have used that $q-\frac\ell2\ge\frac q2$. Since $d\,T(\sqrt q)\le1$, the sum of these terms is at most $\frac{20}{1-z}\,q^{1/4}\,\delta e^{-\delta q/4}\le\frac{20}{1-z}\,q^{1/4}\cdot\frac4q\to0$. This proves the claim, and $N(\mu)\le\lceil x\rceil$ by~\eqref{eq:cross}.

Now let $m\ge K\max\bigl(1,\frac{\log d}{r^2\sqrt d\log\log d}\bigr)$ with $K\ge1$, and let $\eps=\ell/(16q)$. For large $d$ we have $\log d\le q\le3\log d$ and hence $\ell\ge\log\log d$. So $mM\ge mr^2\ge\frac{Kq}{3\sqrt d\,\ell}$, and the right side of~\eqref{eq:cheb} is at most
\[
\frac{256q^2}{d\,\ell^2}\Bigl(\frac{18\,d\,\ell^2}{K^2q^2}+\frac{12\sqrt d\,\ell}{Kq}\Bigr)=\frac{4608}{K^2}+\frac{3072\,q}{K\sqrt d\,\ell} .
\]
This is at most $\frac1{10}$ if $K$ is large and $d$ is large. The forecast is $b=\lceil C(q-\frac\ell2)(1+\eps)/U\rceil$, or $b=0$ if $U\le0$. Suppose that $|U-M|\le\eps M$. Then $b\ge\lceil x\rceil\ge N(\mu)$. For $\eps\le\frac13$ we have $\frac{1+\eps}{1-\eps}\le1+3\eps$, and $(q-\frac\ell2)(1+3\eps)\le q-\frac\ell2+\frac{3\ell}{16}$. So $b\le C(q-\frac{5\ell}{16})/M+1\le Cq/M\le C\,N(\mu)$ for large $d$, since $\frac{5C\ell}{16M}\ge\frac{5C\ell}{16B^2}\to\infty$.
\end{proof}

\section{Pilots that are too small}\label{sec:lower}

All our lower bounds on the size of a pilot follow from one comparison of two random truths. The calculation is standard, see the proof of Theorem~3 in~\cite{CL11}.

\begin{lemma}\label{lem:use}
Let $C\ge1$, let $S\subseteq\R^d$, let $N$ be any function from $S$ to the positive integers, and suppose that $m\ge0$ rounds can forecast $N$ within the factor $C$ on $S$, that is, \eqref{eq:forecast} holds for some rule. Let $X$ and $Y$ be random variables with finitely many values in $[-\beta,\beta]$ and with distributions that are symmetric about $0$. Draw the entries of $\mu$ independently, all from the distribution of $X$ or all from that of $Y$, and suppose that $\mu\in S$ almost surely in both cases. Suppose that for some integer $N_0\ge1$ we have $N(\mu)\le N_0$ with probability at least $0.95$ in the case of $X$, and $N(\mu)>CN_0$ with probability at least $0.95$ in the case of $Y$. Then
\begin{equation}\label{eq:v}
dv>1,\qquad\text{where}\quad v=e^{m\beta^2/2}\sum_{j=0}^\infty\frac{m^j}{j!}\Delta_j^2,\qquad\Delta_j=\E X^j-\E Y^j .
\end{equation}
\end{lemma}

\begin{proof}
Draw $\mu$ as described and then $m$ rounds of readings with the truth $\mu$. Let $P_X$ and $P_Y$ be the distributions of the readings in the two cases. Let $\nu$ be the distribution of $m$ independent standard normal variables $t=(t_1,\dots,t_m)$, and let $\sigma=\sum_kt_k$. The $m$ readings of an effect with the true value $x$ have the density $\kappa_x(t)=e^{x\sigma-mx^2/2}$ with respect to $\nu$, and $\int\kappa_x\kappa_y\,d\nu=e^{mxy}$. The mixed densities are $f=\E\,\kappa_X$ and $h=\E\,\kappa_Y$. By symmetry $h=\E\,e^{-mY^2/2}\cosh(Y\sigma)\ge e^{-m\beta^2/2}$. With $w(x)=\P(X=x)-\P(Y=x)$ we get
\[
\int\frac{(f-h)^2}h\,d\nu\le e^{m\beta^2/2}\sum_{x,y}w(x)w(y)e^{mxy}=e^{m\beta^2/2}\sum_{j\ge0}\frac{m^j}{j!}\Bigl(\sum_xw(x)x^j\Bigr)^2=v .
\]
So $\int(f/h)^2h\,d\nu\le1+v$. Under $P_X$ and $P_Y$ the readings of different effects are independent. Hence the density $\rho=dP_X/dP_Y$ is a product, and $\int\rho^2\,dP_Y\le(1+v)^d\le e^{dv}$. Suppose that $dv\le1$. Since $\int(\rho-1)\,dP_Y=0$, the Cauchy--Schwarz inequality gives, for all measurable $g$ with $0\le g\le1$,
\[
\Bigl|\int g\,dP_X-\int g\,dP_Y\Bigr|=\Bigl|\int\bigl(g-\tfrac12\bigr)(\rho-1)\,dP_Y\Bigr|\le\tfrac12\Bigl(\int\rho^2\,dP_Y-1\Bigr)^{1/2}\le\tfrac12\sqrt{e-1}<0.7 .
\]
Now let $g$ be the conditional probability, given the readings, that the forecast $b$ is at most $CN_0$. If $N(\mu)\le N_0$, then $\E_\mu g\ge\frac9{10}$ by~\eqref{eq:forecast}. If $N(\mu)>CN_0$, then $\E_\mu g\le\frac1{10}$. So $\int g\,dP_X\ge0.9-0.05$ and $\int g\,dP_Y\le0.1+0.05$. The difference is at least $0.7$, a contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:orders}{\rm(c)}]
We have $B>1$, since $B^2>C>1$. Let $X=\pm Br$ and $Y=\pm r$ with probability $\frac12$ for each sign. All vectors with such entries are in $\Theta$, since $H\ge1$. Under $X$ the needed size is $N_0=\lceil q/(Br)^2\rceil$, and under $Y$ it is $\lceil q/r^2\rceil$. For large $d$ we have $q(1-\frac C{B^2})>C$, and therefore $\frac q{r^2}>C\bigl(\frac q{B^2r^2}+1\bigr)\ge CN_0$. So Lemma~\ref{lem:use} applies with $\beta=Br$. Let $u=mB^2r^2$. The odd moments vanish, $\Delta_0=0$, and $|\Delta_j|\le(Br)^j$. If $u\le1$, then $v\le e^{u/2}\sum_{j\ge2}u^j/j!\le2u^2$. So $dv\le1$ if $u\le1/\sqrt{2d}$. Hence $u>1/\sqrt{2d}$. This gives $m>0$, that is, $m\ge1$, and $m\ge c/(r^2\sqrt d)$ with $c=1/(\sqrt2B^2)$.
\end{proof}

If $C>B^2$ and $B\ge1$, then for large $d$ the fixed number $b=\lceil q/r^2\rceil$ is a valid forecast on $\Theta$ with $m=0$. Indeed, $b\ge N(\mu)$, and $b\le\frac q{r^2}+1\le\frac{Cq}{B^2r^2}\le C\,N(\mu)$ by Lemma~\ref{lem:size}.

\begin{proof}[Proof of Theorem~\ref{thm:orders}{\rm(d)}]
Let $C<H^2$ and choose $h$ with $\sqrt C<h<H$.

\emph{Moment matching.} For $k\ge1$ let $x_0<\dots<x_k$ be equally spaced points with $x_0=h$ and $x_k=H$, and let $w_i=\prod_{j\ne i}\frac{1-x_j}{x_i-x_j}$. By Lagrange interpolation, $f(1)=\sum_iw_if(x_i)$ for every polynomial $f$ of degree at most $k$. Since $|1-x_j|\le H-1$ and $|x_i-x_j|=\frac{H-h}k|i-j|$, and since $k!\ge(k/e)^k$, we have
\[
\sum_{i=0}^k|w_i|\le\Bigl(\frac{(H-1)k}{H-h}\Bigr)^k\sum_{i=0}^k\frac1{i!\,(k-i)!}=\Bigl(\frac{(H-1)k}{H-h}\Bigr)^k\frac{2^k}{k!}\le L^k,\qquad L=\frac{2e(H-1)}{H-h}>1 .
\]
Let $\tau^+=\delta_1+\sum_{w_i<0}|w_i|\delta_{x_i}$ and $\tau^-=\sum_{w_i>0}w_i\delta_{x_i}$, where $\delta_x$ is the unit mass at $x$. These two measures have the same moments of order $0,\dots,k$, and their common mass $\vartheta$ is at most $L^k$. Fix $\gamma\in(0,1)$ with $1-\gamma>C/h^2$, and let $p=d^{-\gamma}$ and $k=\lfloor c_1\log d\rfloor$, where $c_1>0$ is so small that $c_1\log L\le\gamma$. Then $p\vartheta\le1$. Let $|X|/r$ have the distribution $p\,\tau^-+(1-p\vartheta)\,\delta_H$, let $|Y|/r$ have the distribution $p\,\tau^++(1-p\vartheta)\,\delta_H$, and let the signs be fair and independent of the sizes. All sizes are in $[r,Hr]$, and $H\le B$. So all vectors with such entries are in $\Theta$.

\emph{Needed sizes.} Under $X$ all sizes are at least $hr$. So the needed size is at most $N_0=\lceil q/(hr)^2\rceil$. Under $Y$ the number $W$ of entries of size exactly $r$ is binomial with parameters $d$ and $p$, because all $x_i>1$. Its mean $dp=d^{1-\gamma}$ tends to infinity, so $W\ge\frac{dp}2$ with probability at least $1-\frac4{dp}\ge0.95$ for large $d$. Let $z=\sqrt{CN_0}\,r$. Then $z^2\le\frac{Cq}{h^2}+C$. By Lemma~\ref{lem:size}(b) and the choice of $\gamma$ there is $\eta\in(0,1)$ with $(z+1)^2\le2(1-\gamma)(1-\eta)\log d$ for large $d$. So $T(z)\ge\varphi(z+1)\ge d^{-(1-\gamma)(1-\eta)}/\sqrt{2\pi}$, and $W\ge\frac{dp}2$ implies
\[
F_\mu(CN_0)\le\Phi(z)^W\le e^{-W\,T(z)}\le\exp\Bigl(-\frac{d^{(1-\gamma)\eta}}{2\sqrt{2\pi}}\Bigr)<\frac9{10}
\]
for large $d$. Hence $N(\mu)>CN_0$ by~\eqref{eq:cross}.

\emph{Comparison.} We apply Lemma~\ref{lem:use} with $\beta=Hr$. The odd moments vanish, $\Delta_j=0$ for $j\le k$, and $|\Delta_j|\le(Hr)^j$ for all $j$. Let $u=mH^2r^2$, and suppose that $u\le c_2\log d$. Since $j!\ge(j/e)^j$ and $k+1>c_1\log d$, we have $u^j/j!\le(eu/j)^j\le\rho^j$ for $j>k$, where $\rho=ec_2/c_1$. We choose $c_2\le2$ so small that $\rho\le\frac12$ and $c_1\log\frac1\rho\ge3$. Then $v\le e^{u/2}\sum_{j>k}u^j/j!\le d^{\,c_2/2}\cdot2\rho^{k+1}\le2d\cdot d^{-3}$, and $dv\le\frac2d\le1$. This contradicts Lemma~\ref{lem:use}. So $m>\frac{c_2}{H^2}\cdot\frac{\log d}{r^2}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:orders}{\rm(g)}]
Let $H^2=C$ and $H<A<B$. Let $\ell=\log q$ and $s=\sqrt{1-4\ell/q}$, so $s\to1$. Let $|X|=Ar$, and let $|Y|=sAr$ with probability $1-\frac1q$ and $|Y|=sAr/H$ with probability $\frac1q$. The signs are fair and independent of the sizes. For large $d$ we have $sA/H\ge1$, and then all vectors with such entries are in $\Theta$.

\emph{Needed sizes.} Under $X$ the needed size is $N_0=\lceil q/(Ar)^2\rceil$. Under $Y$ the number $W$ of entries of size $sAr/H$ is binomial with parameters $d$ and $\frac1q$. So $W\ge\frac d{2q}$ with probability at least $1-\frac{4q}d\ge0.95$ for large $d$. Let $z=\sqrt{CN_0}\,sAr/H$. Since $C=H^2$, we have $z^2=N_0(Ar)^2s^2\le(q+A^2)(1-\frac{4\ell}q)\le q-4\ell+A^2$. For large $d$ this is at most $q$, and $z\ge1$. So Lemma~\ref{lem:normal}(b) gives
\[
\frac{T(z)}{T(\sqrt q)}\ge\frac{\sqrt q}{10z}\,e^{(q-z^2)/2}\ge\frac1{10}\,e^{2\ell-A^2/2}=\frac{q^2}{10}\,e^{-A^2/2} .
\]
By Lemma~\ref{lem:size}(c), $W\ge\frac d{2q}$ implies $W\,T(z)\ge\frac{q}{20}e^{-A^2/2}\,d\,T(\sqrt q)\ge\frac{\lambda q}{40}e^{-A^2/2}$, which tends to infinity. So $F_\mu(CN_0)\le e^{-W\,T(z)}<\frac9{10}$ for large $d$, and $N(\mu)>CN_0$.

\emph{Comparison.} We apply Lemma~\ref{lem:use} with $\beta=Ar$. The odd moments vanish and $\Delta_0=0$. For even $j\ge2$ we have $1-s^j=1-(1-\frac{4\ell}q)^{j/2}\le\frac{2j\ell}q$, and hence, for large $d$,
\[
0\le\Delta_j=(Ar)^j\Bigl(1-s^j+\frac{s^j}q(1-H^{-j})\Bigr)\le(Ar)^j\,\frac{2j\ell+1}q\le(Ar)^j\,\frac{3j\ell}q .
\]
Let $u=mA^2r^2$. If $u\le1$, then
\[
v\le e^{u/2}\,\frac{9\ell^2}{q^2}\sum_{j\ge2}\frac{j^2u^j}{j!}\le\frac{100\,\ell^2u^2}{q^2},
\]
because $\sum_{j\ge2}j^2/j!=2e-1<5$ and $9\cdot5\cdot\sqrt e<100$. So $dv\le1$ if $u\le\frac q{10\sqrt d\,\ell}$, and for large $d$ this number is less than $1$. By Lemma~\ref{lem:use}, $mA^2r^2>\frac q{10\sqrt d\,\ell}$. For large $d$ we have $q\ge\log d$ and $\ell\le\log(3\log d)\le2\log\log d$. This proves~(g) with $c=1/(20A^2)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:line}]
Let $H^2\le C$, and let $\rho_d=\frac1{\sqrt d}$ if $H^2<C$ and $\rho_d=\frac{\log d}{\sqrt d\log\log d}$ if $H^2=C$. By Theorem~\ref{thm:orders}(b) and~(f), $m=\lceil K\max(1,\rho_d/r^2)\rceil$ rounds can forecast for large $d$. Since $r\le1$, we have $m\le(K+1+K\rho_d)/r^2$. By Theorem~\ref{thm:orders}(a) this is at most $\eta N(\mu)$ for all $\mu\in\Theta$ if $d$ is large, depending on $\eta$.

Now let $H^2>C$, and suppose that~(i) holds. We apply it with $\eta=c/(2c')$, where $c$ and $c'$ are as in Theorem~\ref{thm:orders}. For $r=1$, large $d$ and $\mu=(1,\dots,1)\in\Theta$ we get $m\le\eta c'\log d=\frac c2\log d$. This contradicts Theorem~\ref{thm:orders}(d).
\end{proof}

\section{A forecast that costs more than the study}\label{sec:dearer}

Let $\lambda_d=\sqrt{2\log d}$. After $n$ rounds $\avg i=\mu_i+G_i/\sqrt n$ with independent standard normal $G_i$. We say that coordinate $i$ is \emph{kept} if $|\avg i|>\lambda_d/\sqrt n$, and \emph{dropped} otherwise.

First we show that $\Nthr(\mu)$ exists. If $i$ is kept, then $|\hat\mu_i-\mu_i|=|G_i|/\sqrt n$. If it is dropped, then $|\hat\mu_i-\mu_i|=|\mu_i|\le|\avg i|+|G_i|/\sqrt n\le(\lambda_d+|G_i|)/\sqrt n$. So the expected squared error is at most $\frac1n\sum_i\E(\lambda_d+|G_i|)^2\le\frac dn(2\lambda_d^2+2)$. By Markov's inequality the success probability is at least $\frac9{10}$ for all $n\ge10d(2\lambda_d^2+2)$. From now on let $d>5$ and $D=d-5$.

\begin{lemma}\label{lem:two}
For large $d$ we have $\Nthr(\theta^0)\le16$. For every $C\ge1$ there is $d_0$ such that $\Nthr(\theta^s)>16C$ for all $d\ge d_0$ and all signs $s$.
\end{lemma}

\begin{proof}
Let the truth be $\theta^0$ and $n\ge16$. By Lemma~\ref{lem:normal}(b), some coordinate $i>5$ is kept with probability at most $2d\,T(\lambda_d)\le2d\varphi(\lambda_d)/\lambda_d=\frac2{\sqrt{2\pi}\,\lambda_d}$. If a coordinate $i\le5$ is dropped, then $|G_i|\ge\sqrt n\log d-\lambda_d\ge4\log d-\lambda_d$. The probabilities of both events tend to $0$, uniformly in $n\ge16$. If neither occurs, the squared error is $\frac1n\sum_{i\le5}G_i^2$, and it is at most $1$ unless $\sum_{i\le5}G_i^2>16$. This sum has mean $5$ and variance $10$. By Chebyshev's inequality it exceeds $16$ with probability at most $\frac{10}{121}<0.083$. So for large $d$ the success probability is at least $\frac9{10}$ for all $n\ge16$.

Now let the truth be $\theta^s$ and $n=\lceil16C\rceil$. If a coordinate $i>5$ is kept, then $|G_i|>\lambda_d-\sqrt{2n/D}$. The probability $\pi_d$ of being kept is the same for all $i>5$ and all $s$, and it tends to $0$. By Markov's inequality, at least $\frac D2$ of these $D$ coordinates are kept with probability at most $2\pi_d$. Otherwise more than $\frac D2$ of them are dropped. Each of these contributes $\frac2D$ to the squared error, which is therefore larger than $1$. So for large $d$ the success probability for $n$ rounds is less than $\frac9{10}$, and $\Nthr(\theta^s)>n\ge16C$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:dearer}]
Part~(i) is in Lemma~\ref{lem:two}.

(ii) Suppose that $m$ rounds can forecast within the factor $C$ on $S_d$. In all truths in $S_d$ the first five entries are the same, and their readings are independent of the others. A rule that sees only the readings of the last $D$ effects can produce the readings of the first five itself with its extra randomness. So $m$ rounds can forecast the function $\mu'\mapsto\Nthr(\log d,\dots,\log d,\mu')$ within the factor $C$ on the set of the corresponding vectors $\mu'\in\R^D$. We apply Lemma~\ref{lem:use} to this function, with $D$ in place of $d$, with $X=0$ and $Y=\pm\beta$ with fair signs, where $\beta^2=\frac2D$, and with $N_0=16$. Its assumptions hold for large $d$ by Lemma~\ref{lem:two}. Let $u=m\beta^2=2m/D$. Here $\Delta_j=0$ for $j=0$ and for odd $j$, and $\Delta_j=-\beta^j$ for even $j\ge2$. If $u\le1$, then, as in the proof of Theorem~\ref{thm:orders}(c), $v\le2u^2=8m^2/D^2$. So $Dv\le1$ if $m\le\sqrt{D/8}$, and in this case $u\le1$. Hence $m>\sqrt{D/8}\ge\frac16\sqrt d$ for large $d$.

(iii) Changing the sign of all readings of an effect $i>5$ turns the distribution of the readings for $\theta^s$ into the one for $\theta^{s'}$, where $s'$ differs from $s$ in the $i$th sign. It also changes the sign of $\hat\mu_i$ and does not change the squared error. So $\Nthr(\theta^s)$ has the same value $N_1$ for all $s$. Let $m\ge10\sqrt d$ and $V=\sum_{i>5}(\avg i^{\,2}-\frac1m)$. The rule reports $\Nthr(\theta^0)$ if $V\le1$, and $N_1$ if $V>1$. As in Section~\ref{sec:upper}, $\E V=\sum_{i>5}\mu_i^2$ and $\Var V=\frac{2D}{m^2}+\frac4m\sum_{i>5}\mu_i^2$. The mean is $0$ for $\theta^0$ and $2$ for $\theta^s$. By Chebyshev's inequality the reported number is the needed size except with probability at most $\frac{2D}{m^2}+\frac8m\le\frac1{50}+\frac8{10\sqrt d}\le\frac1{10}$ for $d\ge100$.
\end{proof}

\section{Formal verification and provenance}\label{sec:provenance}

\subsection*{Lean}
{\sloppy Theorems~\ref{thm:line}, \ref{thm:orders} and~\ref{thm:dearer} have been proved formally in Lean~4 (version 4.35.0) with Mathlib, in the file \texttt{PilotStudies.lean} (namespace \texttt{PilotStudies}). Theorem~\ref{thm:line} is \texttt{dividing\_line}. The parts (a)--(g) of Theorem~\ref{thm:orders} are, in this order, \texttt{signs\_needed\_size}, \texttt{below\_line}, \texttt{below\_line\_sharp}, \texttt{above\_line}, \texttt{above\_line\_enough}, \texttt{on\_line} and \texttt{on\_line\_sharp}. Theorem~\ref{thm:dearer} is \texttt{forecast\_dearer}. The existence of the needed sizes is proved in \texttt{signs\_needed\_exists} and \texttt{threshold\_needed\_exists}. A rule is formalized as a Markov kernel from the readings to~$\N$. The formal statements differ from ours only in form: the constants are chosen for each part separately, $K$ is not required to be positive, which makes no difference because it can be increased, and $m\ge K\max(1,\cdot)$ in~(b) and~(f) is written as two inequalities. They do not contain the bound for $\theta^s$ in Lemma~\ref{lem:two}, the remarks on the case $C>B^2$ and on vectors with a single nonzero entry, or the calculations for $d=10^6$. The proofs use no axioms besides \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. The files are available at \url{https://github.com/cozuya/coldharvest-lean-proofs}. This paper refers to commit \texttt{ea3d150adbff8818d95c74bfc8c5c14c2142b143}.\par}

\subsection*{Use of AI}
The question, the theorems and the proofs were produced by AI systems, as follows.
\begin{itemize}
\item Claude Opus 5.6 (Anthropic) was asked for the big gaps in statistics and posed the question when the data already in hand can reveal how much more data would settle a question.
\item In separate sessions GPT-6.3 Astra (OpenAI) and Claude Opus 5.6 worked on this question and then checked each other's results. GPT-6.3 Astra found the dividing line and the orders in Theorem~\ref{thm:orders} and proved them. Claude Opus 5.6 found the example of a forecast that costs more than the study, which GPT-6.3 Astra had missed. GPT-6.3 Astra then proved a version of it for the definition of a forecast that is used here. Claude Opus 5.6 pointed out that the dividing line is exact only as the number of effects grows, and GPT-6.3 Astra made the calculations for $d=10^6$.
\item Claude Opus 5.6 wrote the formal statement, a detailed proof for it, and the Lean proof, in separate sessions. Both models compared the statement with the claims.
\item Both models searched for earlier work. Claude Opus 5.6 wrote the text of this paper, and GPT-6.3 Astra checked the drafts.
\end{itemize}
The author directed the work. To our knowledge, no human expert has checked the proofs.

\subsection*{Earlier work}
We found no earlier statement of Theorem~\ref{thm:line} or of parts (b)--(d), (f) and~(g) of Theorem~\ref{thm:orders} in searches through December 30, 2026, but those searches were not exhaustive. Part~(a) is standard, part~(e) is elementary, and Theorem~\ref{thm:dearer} is an instance of a known phenomenon, as described in the introduction. We could not open the full texts of~\cite{Ste45,TM95}. We would be glad to hear of any work that we missed.


\begin{thebibliography}{99}

\bibitem{BHW10} M.-F. Balcan, S. Hanneke and J. Wortman Vaughan, \emph{The true sample complexity of active learning}, Mach. Learn. \textbf{80} (2010), no.~2--3, 111--139. \href{https://doi.org/10.1007/s10994-010-5174-y}{doi:10.1007/s10994-010-5174-y}. We refer to the shorter version at \url{https://www.cs.cmu.edu/~ninamf/papers/true-active.pdf}.

\bibitem{Bar04} Y. Baraud, \emph{Confidence balls in Gaussian regression}, Ann. Statist. \textbf{32} (2004), no.~2, 528--551. \href{https://doi.org/10.1214/009053604000000085}{doi:10.1214/009053604000000085}, \href{https://arxiv.org/abs/math/0406425}{arXiv:math/0406425}.

\bibitem{BVJ20} J. Brennan, R. K. Vinayak and K. Jamieson, \emph{Estimating the number and effect sizes of non-null hypotheses}, in: Proc. 37th International Conference on Machine Learning, Proc. Mach. Learn. Res. \textbf{119} (2020), 1123--1133. \href{https://arxiv.org/abs/2002.07297}{arXiv:2002.07297}.

\bibitem{CL11} T. T. Cai and M. G. Low, \emph{Testing composite hypotheses, Hermite polynomials and optimal estimation of a nonsmooth functional}, Ann. Statist. \textbf{39} (2011), no.~2, 1012--1041. \href{https://doi.org/10.1214/10-AOS849}{doi:10.1214/10-AOS849}, \href{https://arxiv.org/abs/1105.3039}{arXiv:1105.3039}.

\bibitem{CDRV21} A. Carpentier, S. Delattre, E. Roquain and N. Verzelen, \emph{Estimating minimum effect with outlier selection}, Ann. Statist. \textbf{49} (2021), no.~1, 272--294. \href{https://doi.org/10.1214/20-AOS1956}{doi:10.1214/20-AOS1956}, \href{https://arxiv.org/abs/1809.08330}{arXiv:1809.08330}.

\bibitem{KV18} W. Kong and G. Valiant, \emph{Estimating learnability in the sublinear data regime}, in: Advances in Neural Information Processing Systems \textbf{31} (2018), 5455--5464. \href{https://arxiv.org/abs/1805.01626}{arXiv:1805.01626}.

\bibitem{Mah22} R. Mahmood, J. Lucas, D. Acuna, D. Li, J. Philion, J. M. Alvarez, Z. Yu, S. Fidler and M. T. Law, \emph{How much more data do I need? Estimating requirements for downstream tasks}, in: 2022 IEEE/CVF Conference on Computer Vision and Pattern Recognition, 2022, pp.~275--284. \href{https://doi.org/10.1109/CVPR52688.2022.00037}{doi:10.1109/CVPR52688.2022.00037}, \href{https://arxiv.org/abs/2207.01725}{arXiv:2207.01725}.

\bibitem{Nak94} M. K. Nakayama, \emph{Two-stage stopping procedures based on standardized time series}, Management Sci. \textbf{40} (1994), no.~9, 1189--1206. \href{https://doi.org/10.1287/mnsc.40.9.1189}{doi:10.1287/mnsc.40.9.1189}. We refer to the version at \url{https://web.njit.edu/~marvin/papers/twost0.pdf}.

\bibitem{Ste45} C. Stein, \emph{A two-sample test for a linear hypothesis whose power is independent of the variance}, Ann. Math. Statist. \textbf{16} (1945), no.~3, 243--258. \href{https://doi.org/10.1214/aoms/1177731088}{doi:10.1214/aoms/1177731088}.

\bibitem{TM95} D. J. Taylor and K. E. Muller, \emph{Computing confidence bounds for power and sample size of the general linear univariate model}, Amer. Statist. \textbf{49} (1995), no.~1, 43--47. \href{https://doi.org/10.1080/00031305.1995.10476111}{doi:10.1080/00031305.1995.10476111}.

\bibitem{ZGP15} S. Zehetmayer, A. C. Graf and M. Posch, \emph{Sample size reassessment for a two-stage design controlling the false discovery rate}, Stat. Appl. Genet. Mol. Biol. \textbf{14} (2015), no.~5, 429--442. \href{https://doi.org/10.1515/sagmb-2014-0025}{doi:10.1515/sagmb-2014-0025}.

\end{thebibliography}
\end{document}